\documentclass[reqno,11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\setlist{nosep,leftmargin=*}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\topp}{top}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\dist}{dist}
\newcommand{\dimv}{\underline{\dim}\,}
\newcommand{\la}{\lambda}
\newcommand{\al}{\alpha}
\newcommand{\om}{\omega}
\newcommand{\ka}{\kappa}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\hb}{\hbar}
\newcommand{\pre}{\preccurlyeq}
\newcommand{\bw}{\mathbf{w}}

\begin{document}

\title{Simple spectrum of extremal fixed points of quiver varieties}
\author{Jaideep Sai Padhi}
\address{Department of Computer Science, Purdue University, West Lafayette, IN 47907}
\email{jpadhi@purdue.edu}
\date{December 29, 2026}

\begin{abstract}
Let $\mu=w\la$ be an extremal weight. Then the Nakajima quiver variety $\mathfrak M(\la-\mu,\la)$ is a single point.
Dinkins, Karpov and Krylov asked for which $w$ the torus $T=F\times\C^\times_\hb$, with $F$ a flavor torus, acts on
this point with simple spectrum. Let $F$ lie in the framing torus, and group the framing lines into classes on which
$F$ acts by the same character. We show that the spectrum is simple if and only if, for each class, an explicit integer
recursion along a reduced word for $w$ never goes above $1$. This holds for every quiver without loops, and for trees
$F$ may be any flavor torus. Next let the quiver be star-shaped with branch vertex $t$, which covers types $D$ and $E$,
and let $\la$ be fundamental. Then the spectrum is simple if and only if every reduced word for $w$ satisfies
$\langle\al_t^\vee,s_{i_{p+1}}\cdots s_{i_\ell}\la\rangle=1$ at each letter $i_p=t$. In type $D_n$ with $\la=\om_k$ and
$2\le k\le n-2$, this is the same as $v_{n-2}\le2$, and for minuscule $\la$ the spectrum is always simple. Together
these results answer the question in every finite type. Finally, let $\la$ be fundamental and suppose the spectrum
is simple. Then in finite type each step adds at most $3$ elements to the point, and at most $2$ in type $D$.
\end{abstract}

\maketitle

\section{Introduction}

Let $\Gamma$ be a finite graph without loops, with vertex set $I$. Let $W$ be the Weyl group of the symmetric
Kac--Moody algebra of $\Gamma$. Let $\la=\sum_\ka\bw_\ka\om_\ka$ be a dominant weight. Let $w\in W$ have minimal
length in its coset $wW_\la$, and fix a reduced word $w=s_{i_1}\cdots s_{i_\ell}$. We put $\mu=w\la$ and
\[
c_p=\langle\al_{i_p}^\vee,s_{i_{p+1}}\cdots s_{i_\ell}\la\rangle\qquad(1\le p\le\ell).
\]
Each $c_p$ is at least $1$, and $w$ is $\la$-minuscule exactly when every $c_p$ equals $1$ \cite[Def.~5.1]{DKK}.

The quiver variety $\mathfrak M(\la-\mu,\la)$ is a single point. The torus $T=F\times\C^\times_\hb$ acts on it,
where $F$ is a flavor torus. Suppose that $T$ acts on each tautological space $V_i$ with simple spectrum. Then the
vertex function at this point is a sum over the reverse plane partitions of a colored poset \cite[\S5.4.2]{DKK}.
Dinkins, Karpov and Krylov show that this condition is different from being dominant minuscule, minuscule or fully
commutative. They ask for a combinatorial description of the $w$ that satisfy it.

For a vertex $\ka$, let $I_\ka$ be the injective envelope of the simple module $S_\ka$ among the locally nilpotent
modules over the preprojective algebra $\Pi$ of $\Gamma$. We grade it so that its socle sits in level $1$ and every
arrow lowers the level by one. When $\la=\om_\ka$, the point is an iterated socle of $I_\ka$, built along the reduced
word \cite{GLS,ST}. The group $\C^\times_\hb$ acts on the part of level $a$ at the vertex $i$ by a character, and
different levels give different characters (\S\ref{sec:recursion}).

\begin{theorem}\label{thm:rec}
Let $\la=\om_\ka$. Define functions $x_p\colon I\times\Z\to\Z$ by $x_\ell=0$ and, for $j=i_p$,
\begin{equation}\label{eq:rec}
x_{p-1}(j,a)=[j=\ka][a=1]-x_p(j,a-2)+\sum_{k\sim j}x_p(k,a-1),\qquad x_{p-1}(i,a)=x_p(i,a)\ \text{for }i\ne j.
\end{equation}
Then $x_0(i,a)$ is the dimension of the part of $V_i$ in level $a$. So $\C^\times_\hb$ acts with simple spectrum if
and only if $x_0\le1$. When $\Gamma$ is a tree, the same is true for every flavor torus.
\end{theorem}

For a general dominant $\la$, the point is the direct sum of the points for the weights $w\om_\ka$, one for each
framing line. Let $F$ lie in the framing torus $\prod_i(\C^\times)^{\bw_i}$, and call two framing lines equivalent if $F$
acts on them by the same character. Then graded multiplicities are counted within one class at a time: the spectrum
is simple if and only if, for each class, the sum of the recursions~\eqref{eq:rec} over its lines never exceeds $1$
(Proposition~\ref{prop:framing}). For instance, for $\Gamma=A_1$ and $\la=2\om_1$ the point $s_1\la$ has simple
spectrum for the full framing torus, but not for $\C^\times_\hb$ alone. The recursion~\eqref{eq:rec} is the braid group action on extremal monomials of
$q$-characters \cite{Chari}, read through Nakajima's graded quiver varieties \cite{Nak}. Theorem~\ref{thm:rec} gives a
direct proof of it for every $\Gamma$.

We write $\nu\pre\mu$ if $\nu=s_{i_{p+1}}\cdots s_{i_\ell}\la$ for some reduced word of $w$ and some $p$. This is the
left weak order on $W\la$. We call $\Gamma$ star-shaped if it is a tree with exactly one vertex $t$ of degree at least
$3$.

\begin{theorem}\label{thm:main}
Let $\Gamma$ be star-shaped with branch vertex $t$, and let $\la$ be fundamental. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The torus $T=F\times\C^\times_\hb$ acts on the point of $\mathfrak M(\la-\mu,\la)$ with simple spectrum, for one
(equivalently, every) flavor torus $F$.
\item $\langle\al_t^\vee,\nu\rangle\ge-1$ for every $\nu\pre\mu$.
\item Every reduced word for $w$ has $c_p=1$ at every letter $i_p=t$.
\end{enumerate}
\end{theorem}

Every reduced word gives the same module. But one word alone may not show that the spectrum fails to be simple
(Example~\ref{ex:words}). Theorem~\ref{thm:main} is false for trees with two branch vertices (Example~\ref{ex:Dt5}).

\begin{corollary}\label{cor:D}
In type $D_n$, let $\la=\om_k$ with $2\le k\le n-2$, and write $\la-\mu=\sum_iv_i\al_i$. Then the spectrum is simple
if and only if $v_{n-2}\le2$. For minuscule $\la$ the spectrum is always simple.
\end{corollary}

These results answer the question of \cite[\S5.4.2]{DKK} in every finite type.

\begin{corollary}\label{cor:ADE}
Let $\Gamma$ be of type $A$, $D$ or $E$, let $\la$ be dominant and let $F$ be any flavor torus. Choose a basis of each
framing space $W_i$ made of $F$-eigenlines, and let $\ka_1,\dots,\ka_r$ be their vertices. Then $T$ acts on the point
of $\mathfrak M(\la-\mu,\la)$ with simple spectrum if and only if
\begin{enumerate}[label=\textup{(\alph*)}]
\item every $w\om_{\ka_b}$ has simple spectrum, which always holds in type $A$ and is decided by
Theorem~\ref{thm:main} in types $D$ and $E$, and
\item whenever $F$ acts on two lines $b\ne b'$ by the same character, the cells $(i,a)$ with $x_0(i,a)=1$ for
$\ka_b$ and for $\ka_{b'}$ are disjoint. In particular $\ka_b\ne\ka_{b'}$, unless $w\om_{\ka_b}=\om_{\ka_b}$.
\end{enumerate}
For the full framing torus, condition \textup{(b)} is empty.
\end{corollary}

\begin{proof}
Since $\Gamma$ is a tree, the part of $F$ that scales the arrows does not split any graded piece
(Theorem~\ref{thm:rec}), and the part in $\prod_iGL(W_i)$ is conjugate into the diagonal torus of the chosen basis. So
Proposition~\ref{prop:framing} applies, and it gives (a) and (b). In type $A$ every fundamental weight is minuscule, and
for minuscule $\la$ the point is the heap module of $w$, in which the elements of one color form a chain and so lie in
different levels \cite[\S5.2]{DKK}. Two lines at the same vertex share the cell $(\ka,1)$ as soon as $w\om_\ka\ne\om_\ka$.
\end{proof}

We also bound the sizes $c_p$. In types $A$ and $D$ we have $c_p\le1$ and $c_p\le2$ for every fundamental $\la$.
In type $E$, let $\la$ be fundamental and let $\mu$ have simple spectrum. Then $c_p\le3$ (Theorem~\ref{thm:cp}). Both
hypotheses are needed: for $E_7$ and $\la=\om_4$ some steps have size $4$, and so does the step $s_1$ for $A_1$ and
$\la=4\om_1$. On the cyclic quiver $\widetilde A_{n-1}$, let $\la$ be fundamental and take $T=\C^\times_\hb$. If the
spectrum is simple, the largest possible $c_p$ is $n$ when $n$ is odd and $n/2$ when $n$ is even
(Theorem~\ref{thm:cyclic}). Here the choice of torus matters, because the cycle has an extra flavor torus that scales
the two orientations differently. On the three-cycle, this larger torus gives simple spectrum with a step of size $4$.

\section{The recursion}\label{sec:recursion}

Let $\la=\om_\ka$. Take a submodule $X\subseteq I_\ka$ and a vertex $j$. The socle step of color $j$ replaces $X$ by
the preimage of the $S_j$-isotypic part of $\soc(I_\ka/X)$. It only changes the part of $X$ at $j$, and doing it twice
in a row adds nothing the second time. We start from $X=0$ and apply the steps $i_\ell,\dots,i_1$. This gives modules
$V(\mu^{(p)})$, where $\mu^{(p)}=s_{i_{p+1}}\cdots s_{i_\ell}\la$, and $\dimv V(\mu^{(p)})=\la-\mu^{(p)}$
\cite[Cor.~9.2]{GLS}. By \cite[Thm.~4.4, Prop.~4.9]{ST}, $V(\mu)$ is the only submodule of $I_\ka$ with this
dimension vector, and it is the point of $\mathfrak M(\la-\mu,\la)$. This holds for every $\Gamma$ without loops. In
the convention of \cite[(74)]{DKK}, $\hb$ has weight $1$ on every arrow and $2$ on the framing. So it acts on the part
of level $a$ by a character that determines $a$. If $\mu$ has simple spectrum, then so does every $\mu^{(p)}$,
because $V(\mu^{(p)})\subseteq V(\mu)$.

For $u\in\Z^I$ we put $\delta(u)=2u_\ka-(u,u)$. Let $U\subseteq I_\ka$ be a submodule. Then $\End U$ sits inside
$\Hom(U,I_\ka)$, which has dimension $(\dimv U)_\ka$. Crawley-Boevey's formula \cite[Lem.~1]{CB} says that
\[
\dim\Ext^1(M,N)=\dim\Hom(M,N)+\dim\Hom(N,M)-(\dimv M,\dimv N).
\]
Applied with $M=N=U$, it gives $\delta(\dimv U)\ge0$. For $\mu'\in W\la$ we also have
$\delta(\la-\mu')=(\la,\la)-(\mu',\mu')=0$. Now apply $\Hom(S_j,-)$ to $0\to X\to I_\ka\to I_\ka/X\to0$ and use the
same formula. This shows that a step of color $j$ at $X=V(\mu')$ adds $\dim\Hom(S_j,I_\ka/X)=\langle\al_j^\vee,\mu'\rangle
+\dim\topp_jX$ dimensions.

\begin{lemma}\label{lem:top}
Let $X=V(\mu')$ with $\mu'\in W\la$, and put $c=\langle\al_j^\vee,\mu'\rangle$. If $c\ge0$, then $\topp_jX=0$ and a
step of color $j$ adds $c$ dimensions. If $c=-1$, then $\dim\topp_jX=1$.
\end{lemma}

\begin{proof}
The step adds $d=c+\dim\topp_jX$ dimensions, all at $j$, and $d\ge0$. A direct calculation shows that $\delta$ of the
new dimension vector is $2d(c-d)$, and this must be at least $0$. If $c\ge0$, then $d\ge c$, so $d=c$. If $c=-1$, then
$d=0$.
\end{proof}

\begin{proposition}\label{prop:graded}
Let $X=V(\mu')$ with $\langle\al_j^\vee,\mu'\rangle\ge0$, and put $x(i,a)=\dim X_i[a]$. After a step of color $j$,
\[
\dim X_j[a]=[j=\ka][a=1]-x(j,a-2)+\sum_{k\sim j}x(k,a-1).
\]
\end{proposition}

\begin{proof}
Write $S_j\langle a\rangle$ for $S_j$ placed in level $a$. The elements that the step adds in level $a$ span the
$S_j\langle a\rangle$-isotypic part of the socle of $I_\ka/X$. Since $I_\ka$ is injective,
\[
\dim\Hom(S_j\langle a\rangle,I_\ka/X)=[j=\ka][a=1]-\dim\Hom(S_j\langle a\rangle,X)+\dim\Ext^1(S_j\langle a\rangle,X).
\]
There is an exact sequence $\Pi e_j\langle a-2\rangle\to\bigoplus_{k\sim j}\Pi e_k\langle a-1\rangle\to\Pi e_j\langle a\rangle
\to S_j\langle a\rangle\to0$ \cite{BBK,EE}. It shows that the $\Ext^1$ term is the middle cohomology of the complex
$X_j[a]\to\bigoplus_kX_k[a-1]\to X_j[a-2]$. The cokernel of the last map is part of $\topp_jX$, which is $0$ by
Lemma~\ref{lem:top}. Taking Euler characteristics gives the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rec}]
The first part follows by induction along the word from Proposition~\ref{prop:graded}. Now let $\Gamma$ be a tree.
A vector is reached from the socle by a path, and an edge torus acts on it through the product of its edge characters
along the geodesic. This product depends only on the vertex. So an edge torus does not split any graded piece.
\end{proof}

\begin{proposition}\label{prop:framing}
Let $\ka_1,\dots,\ka_r$ be the vertices of the framing lines of $\la$, and let $F$ lie in the framing torus. Then the
point is $\bigoplus_bV(w\om_{\ka_b})$. It has simple spectrum if and only if the following holds: for every set $C$
of framing lines on which $F$ acts by a single character, the sum of the recursions~\eqref{eq:rec} for the $\ka_b$
with $b\in C$ is never more than $1$. In particular, for the full framing torus the spectrum is simple if and only if
it is simple at every $w\om_{\ka_b}$.
\end{proposition}

\begin{proof}
By \cite{ST}, the point is the only submodule of $\bigoplus_bI_{\ka_b}$ with dimension vector $\la-\mu$. Let $u$ be
minimal in $uW_\la$, with $s_ju>u$. Then the root $u^{-1}\al_j$ is positive, so each summand sees a step of size
$\langle\al_j^\vee,u\om_{\ka_b}\rangle\ge0$. A step of size $0$ adds nothing, by Lemma~\ref{lem:top}. So
$\bigoplus_bV(w\om_{\ka_b})$ has the right dimension vector, and it is the point. It is stable under $F$, and $F$ acts
on its $b$-th summand by the character of the $b$-th line.
\end{proof}

Suppose $\Gamma$ is bipartite. Then the recursion for $\ka_b$ lives on the levels $a$ with
$a\equiv\dist(i,\ka_b)+1\pmod2$. So two framing lines at odd distance never meet. Two lines at the same vertex $\ka$
with the same character do meet, unless $w\om_\ka=\om_\ka$.

\section{Star-shaped quivers}\label{sec:star}

Let $\Gamma$ be star-shaped with branch vertex $t$. Every vertex $j\ne t$ lies on an arm, which is a path from a leaf
to a neighbor of $t$. We write $j^+$ for the neighbor of $j$ on the side of $t$, and $P_j$ for the part of the arm
from $j$ out to the leaf. Let $\la=\om_\ka$ and $V=V(\mu)$. For a weight $\nu$ we write $\nu_j=\langle\al_j^\vee,\nu\rangle$.

\begin{lemma}\label{lem:arm}
Let $j\ne t$. The arrow $V_j[a]\to V_{j^+}[a-1]$ is injective, with one exception: $\ka\in P_j$ and
$a=\dist(j,\ka)+1$. In that exceptional case $\dim I_\ka[j,a]=1$.
\end{lemma}

\begin{proof}
Let $i$ be a vertex on an arm, with neighbors $i^+$ and $i^-$. Write $a\colon V_i\to V_{i^+}$ and $b\colon V_i\to
V_{i^-}$. At $i$ the preprojective relation reads $a^*a=\pm b^*b$. So if $ax=0$, then $bx$ is again killed by the
arrow towards $t$. Start with a nonzero vector in the kernel and move it outwards in this way. It ends in
$\soc V\subseteq S_\ka$, which lies in level $1$. This forces $\ka\in P_j$ and $a=\dist(j,\ka)+1$. Finally, the space
$I_\ka[j,\dist(j,\ka)+1]$ is dual to the span of the geodesic path, and this path is not in the ideal of relations.
\end{proof}

\begin{lemma}\label{lem:E1}
Suppose $\mu$ has simple spectrum, $j\ne t$ and $\mu_j>0$. Then $s_j\mu$ has simple spectrum.
\end{lemma}

\begin{proof}
The step only changes $V_j$. Suppose it put two vectors in $V_j[a]$. The arrow to $V_{j^+}[a-1]$, which is at most a
line, would then have a kernel. This contradicts Lemma~\ref{lem:arm}, since in the exceptional degree $I_\ka$ itself
is a line.
\end{proof}

\begin{lemma}\label{lem:E3}
Let $\Gamma$ be any graph without loops. Suppose that $\nu_i=-1$, that $\nu_j\ge0$ for all $j\ne i$, and that
$s_i\nu$ has simple spectrum. Then $\nu$ has simple spectrum.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:top}, $\topp V(\nu)=S_i$. So $V(\nu)$ is generated by a single vector $g$, and the highest level of
$V(\nu)$ at $i$ is the line $\C g$. The module $V(s_i\nu)$ has codimension $1$ in $V(\nu)$, so it is the radical of
$V(\nu)$. Hence the step adds only $g$.
\end{proof}

\begin{lemma}\label{lem:node}
Put $a_0=\dist(t,\ka)+1$. If $\mu$ has simple spectrum, then the levels occupied by $V_t$ are either none or
$a_0,a_0+2,\dots,a_1$ for some $a_1$. If moreover $\mu_t>0$ and $s_t\mu$ has simple spectrum, then $\mu_t=1$.
\end{lemma}

\begin{proof}
Consider a step of color $t$ between two weights with simple spectrum, and suppose it adds an element in a level
$a>a_0$. By Proposition~\ref{prop:graded}, $x(k,a-1)=1$ for some neighbor $k$ of $t$. The level $a-1$ is not the
exceptional level of Lemma~\ref{lem:arm} for $k$, because that level is at most $a_0-1$. So $x(t,a-2)=1$, while
$x(t,a)=0$ before the step. The module $I_\ka$ is zero at $t$ below the level $a_0$. Induction along the word now shows
that such a step adds exactly one element. That element is in level $a_0$ if $V_t=0$, and in level $a_1+2$ otherwise.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First we show that (ii) and (iii) are equivalent. Suppose a letter $i_p=t$ has $c_p\ge2$. Then
$\nu=s_{i_p}\cdots s_{i_\ell}\la$ satisfies $\nu\pre\mu$ and $\nu_t=-c_p$. Conversely, suppose some $\nu\pre\mu$ has
$\nu_t\le-2$. Take a reduced word that passes through $s_t\nu$ and then $\nu$. It has a letter $t$ with $c_p=-\nu_t$.

Next, (i) implies (ii). Suppose some $\nu\pre\mu$ has $\nu_t\le-2$. Then $(s_t\nu)_t\ge2$, so $\nu$ does not have simple
spectrum, by Lemma~\ref{lem:node}. Since simple spectrum passes to every $\nu\pre\mu$, neither does $\mu$.

Finally, (ii) implies (i). Suppose not, and let $\nu\pre\mu$ be minimal among the weights without simple spectrum. The
weights just above $\nu$ are the $s_j\nu$ with $\nu_j<0$ \cite[\S2]{Stem}, and they all have simple spectrum. By
Lemma~\ref{lem:E1}, the only such $j$ is $t$. Then Lemma~\ref{lem:E3} gives $\nu_t\le-2$, which contradicts (ii).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:D}]
Write $\mu=\sum x_ie_i$ in the Bourbaki coordinates, with $t=n-2$. Let $m$ be the number of $-1$'s among
$x_1,\dots,x_t$, and let $r$ be the number of nonzero entries among $x_{n-1},x_n$. Comparing coefficients in
$\la-\mu=\sum_iv_i\al_i$ gives $v_t=k-\sum_{j\le t}x_j=r+2m$. Also, $v$ grows along $\pre$.

Suppose some $\nu\pre\mu$ has $\nu_t\le-2$. If $t$ occurred only once in a reduced word for $\nu$, then the $c_p$ at
that letter would be the coefficient of $\al_\ka$ in a root $u\al_t$ with $u\in W_{I\setminus\{t\}}$. In type $D$ this
coefficient is $1$. So $t$ occurs at least twice, and $v_t(\mu)\ge3$.

Conversely, let $\nu\pre\mu$ be minimal with $v_t(\nu)\ge3$. Then $\nu_j\ge0$ for every $j\ne t$. Suppose
$\nu_t=-1$. Then $v_t(\nu)=3$, so $m=r=1$. Dominance at the vertices $j<t$ forces $x_t=-1$. Then $x_{n-1}=0$, and
dominance at $n-1$ and $n$ forces $x_n=0$. This contradicts $r=1$. So $\nu_t\le-2$. Finally, minuscule weights have
$|\nu_t|\le1$.
\end{proof}

\begin{example}\label{ex:words}
Take $E_6$ with $\la=\om_2$, in the Bourbaki labelling. Let $\nu=(0,1,1,-2,1,0)$ and $\mu=s_5\nu=(0,1,1,-1,-1,1)$.
Then $\mu_t=-1$, but $\nu\pre\mu$, so $\mu$ does not have simple spectrum. The other weight just above $\mu$ is
$s_4\mu=(0,0,0,1,-2,1)$. A reduced word through it has $c_p=1$ at every letter $4$. So this word alone does not see
the failure.
\end{example}

\begin{example}\label{ex:Dt5}
Let $\Gamma=\widetilde D_5$. The vertices $1$ and $2$ are attached to $3$, the vertices $5$ and $6$ are attached to
$4$, and there is an edge from $3$ to $4$. Let $\la=\om_1$. The colors $1,3,2,4,5,6,4,3$ have $c_p=1,\dots,1,2$. By the
recursion~\eqref{eq:rec}, the point has the cells $(1,1)$, $(3,2)$, $(2,3)$, $(4,3)$, $(5,4)$, $(6,4)$, $(4,5)$, $(3,4)$
and $(3,6)$, each once. So $\mu=(2,1,-2,1,0,0)$ has simple spectrum, even though the last step has size $2$ at the
branch vertex $3$. The reason is that the neighbor $4$ of $3$ does not lie on an arm.
\end{example}

\section{The size of the steps}\label{sec:cp}

We have $c_p=\langle\gamma_p^\vee,\la\rangle$, where $\gamma_p=s_{i_\ell}\cdots s_{i_{p+1}}\al_{i_p}$ is a positive root.
So in finite type, $c_p$ is at most the mark of $\ka$ in the highest root. This gives $c_p=1$ in type $A$ and
$c_p\le2$ in type $D$. In type $E$, only the vertices of mark at least $4$ need more work. These are the branch
vertex of $E_7$ and of $E_8$, and the vertices $3$, $5$ and $6$ of $E_8$ (in the Bourbaki labelling).

\begin{theorem}\label{thm:cp}
Let $\Gamma$ be of type $E$ and let $\la$ be fundamental. If $\mu$ has simple spectrum, then every $c_p\le3$, and
$c_p=1$ at every letter $t$. The value $3$ occurs.
\end{theorem}

The value $3$ occurs in $E_6$. Take $\la=\om_4$ and $w=s_2s_4s_5s_6s_3s_4s_5s_1s_3s_4$. The last step has $c_1=3$. By
the recursion~\eqref{eq:rec}, the cells are $(4,1)$; $(2,2)$, $(3,2)$, $(5,2)$; $(1,3)$, $(4,3)$, $(6,3)$; $(2,4)$,
$(3,4)$, $(5,4)$; $(4,5)$; $(2,6)$, each once. The same word gives the same cells in $E_7$ and $E_8$, so $3$ occurs
there as well.

For the proof, let $\Gamma$ be star-shaped with $\deg t=3$. We write $(\beta,\nu)$ for $\langle\beta^\vee,\nu\rangle$.

\begin{lemma}\label{lem:roots}
Suppose $\mu$ has simple spectrum. Let $\nu\pre\mu$, and let $\beta$ be a positive real root in which $\al_t$ has a
positive coefficient $\beta_t$. Then $(\beta,\nu)\ge-1$.
\end{lemma}

\begin{proof}
Suppose that $(\beta,\nu)\le-2$. We argue by induction on the height of $\beta$. If $\beta=\al_t$, this contradicts
Theorem~\ref{thm:main}. Otherwise, $2=(\beta,\beta)=\sum_i\beta_i(\beta,\al_i)$, so there is an $i$ with
$(\beta,\al_i)=1$. If $\beta_t=1$, we can choose $i\ne t$. Indeed, if no such $i$ existed, the sum would give
$2\le(\beta,\al_t)$, and then $\beta=\al_t$. Put $\beta'=\beta-\al_i$. This is a positive root with $\beta'_t>0$. If
$\nu_i\ge0$, then $(\beta',\nu)\le-2$. If $\nu_i<0$, put $\nu'=s_i\nu$. Then $\nu'\pre\nu$ and
$(\beta',\nu')=(\beta,\nu)\le-2$. Either way, the induction applies to $\beta'$.
\end{proof}

Let $J=I\setminus\{t\}$. Its Weyl group $W_J$ is a product of symmetric groups, one for each arm. Fix $\nu\pre\mu$,
and choose $y\in W_J$ such that $\mu'=y\nu$ is dominant for $J$. A step of color $j$ at $\nu$ has size
$c=(\al_j,\nu)=(y\al_j,\mu')$. The root $y\al_j$ is a positive root of some arm $A$. Since $\mu'$ is dominant on the
arms, this gives
\begin{equation}\label{eq:cs}
  c\le s_A:=\textstyle\sum_{i\in A}\mu'_i .
\end{equation}
The group $W_J$ does not change the coefficient of $\al_t$. So Lemma~\ref{lem:roots} applies to the roots
$y^{-1}\al_t$ and $y^{-1}\gamma$, where $\gamma=2\al_t+\sum_{n\sim t}\al_n=s_t(\al_t+\sum_{n\sim t}\al_n)$ is a real root.
The first gives $\mu'_t\ge-1$. The second shows that, if $\mu'_t=-1$, then
\begin{equation}\label{eq:N}
  \textstyle\sum_{n\sim t}\mu'_n\ge1 .
\end{equation}
If $\mu'_t\ge0$, then $\mu'$ is dominant, so $\mu'=\la$ and every $s_A\le1$. So from now on we assume $\mu'_t=-1$.

Write $\la-\mu'=\sum_iv_i\al_i$ with $v\ge0$. Number the vertices of an arm $A$ as $a_1,\dots,a_L$, starting next to
$t$. Put $v_{a_0}=v_t$ and $v_{a_{L+1}}=0$, and let $d^A_r=v_{a_{r-1}}-v_{a_r}$ for $1\le r\le L+1$. Then
$\sum_rd^A_r=v_t$ and $\mu'_{a_r}=d^A_r-d^A_{r+1}+[a_r=\ka]\ge0$. In particular $s_A=d^A_1-d^A_{L+1}+[\ka\in A]$. We use
two facts: $\mu'_t=-1$, and $(\la-v,\la-v)=(\la,\la)$, which says $(v,v)=2v_\ka$. Summing by parts along the arms,
they become
\begin{equation}\label{eq:arms}
  \sum_Ad^A_1=v_t+1+[\ka=t],\qquad\sum_A\sum_r(d^A_r)^2=v_t^2+v_t[\ka=t]+v_\ka(1+[\ka\ne t]).
\end{equation}

\begin{proposition}\label{prop:cpt}
Let $\Gamma$ be star-shaped with arms of lengths $L_1,L_2,L_3$, and let $\la=\om_t$. If $\mu$ has simple spectrum, then
$c_p\le\max_A\min_{B\ne A}(L_B+1)$ for every $p$.
\end{proposition}

\begin{proof}
Here $\ka=t$, so every $d^A$ is nonincreasing and nonnegative. Hence $\sum_r(d^A_r)^2\le d^A_1v_t$ for each arm.
Adding these up and comparing with~\eqref{eq:arms}, we see that equality holds for every arm. So each $d^A$ consists of
$k_A$ copies of a number $m_A$, followed by zeros. Here $k_Am_A=v_t$ and $k_A\le L_A+1$. It follows that $s_A=m_A$ if
$k_A\le L_A$, and $s_A=0$ if $k_A=L_A+1$. Also, $\mu'_{a_1}>0$ only when $k_A=1$.

By~\eqref{eq:N}, some arm $A$ has $k_A=1$. Then $m_A=v_t$, and~\eqref{eq:arms} gives $1/k_B+1/k_C=2/v_t$ for the other
two arms $B$ and $C$. The number $v_t$ is a common multiple of $k_B$ and $k_C$, so it is at least $\max(k_B,k_C)$. But
$\max(k_B,k_C)$ is at least the harmonic mean of $k_B$ and $k_C$, which is $v_t$. So $k_B=k_C=v_t$. This gives
$s_A=v_t\le\min(L_B,L_C)+1$ and $s_B,s_C\le1$. Now~\eqref{eq:cs} gives the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cp}]
The statement about the letters $t$ is Theorem~\ref{thm:main}(iii). By the remark at the start of this section, two
cases remain. The first is $\ka=t$ in $E_7$ and $E_8$, and there Proposition~\ref{prop:cpt} gives the bound $3$. The
second is $\ka=3,5,6$ in $E_8$. In this case we show that $s_A\le3$ for every arm $A$.

Let $S$, $M$ and $G$ be the arms of lengths $1$, $2$ and $4$, and let $K$ be the arm containing $\ka$. Write $\ka=a_q$
and put $e=L_K+1-q$. We shift the differences on $K$ by setting $x^K_r=d^K_r-[r>q]$, and we put $x^A=d^A$ for $A\ne K$.
Then every $x^A$ is nonincreasing. We have $x^K_{q+1}\ge0$, because $\sum_{r>q}d^K_r=v_\ka=(v,v)/2\ge1$. All entries are
nonnegative, except that $x^K$ may end with a run of $z\ge0$ entries equal to $-1$. We write
\[
f_A=x^A_1,\qquad D_A=\sum_rx^A_r(f_A-x^A_r),\qquad g_A=\sum_r(f_A-x^A_r).
\]
Then $g_A\ge s_A=f_A-x^A_{L_A+1}$. For the arm $S$, which has two entries, $D_S=g_S(v_t-g_S)/2$ and $g_S=\mu'_{a_1}$.
The entries of $x^A$ add up to $v_t$, except on $K$, where they add up to $v_t-e$. In these terms~\eqref{eq:arms}
becomes
\begin{equation}\label{eq:shift}
  v_t=30+\tfrac{30e}{L_K+1}-15g_S-10g_M-6g_G,\qquad \sum_AD_A=v_t-e(f_K+1).
\end{equation}
The first number $30+30e/(L_K+1)$ is $50$, $54$ and $48$ for $\ka=3$, $5$ and $6$. We use two simple facts many times.
First, an arm with nonnegative entries has $D_A\ge0$. Each entry $-1$ of $x^K$ adds $-(f_K+1)$ to $D_K$ and $f_K+1$ to
$g_K$. Second, suppose an arm has nonnegative entries and $\mu'_{a_1}=x^A_1-x^A_2>0$. Then every entry after the first
is below $f_A$, so $g_A\ge L_A-1+s_A$. Note also that $g_S\ge4$ would make $v_t<0$. So $s_S\le3$ in every case.

\emph{The case $\ka=3$.} Here $K=M$, and $z\le1$. Suppose first that $s_G\ge4$ and $z=0$. Then $f_G=(v_t+g_G)/5\ge4$.
Together with~\eqref{eq:shift} this gives $g_S=0$, $g_M\le1$ and $g_G\le6$. So $M$ is $(f,f,f)$ or $(f,f,f-1)$, and
$\mu'_{a_1}=0$ on $S$ and on $M$. Then~\eqref{eq:N} needs $\mu'_{a_1}>0$ on $G$, which forces $g_G\ge7$. This is a
contradiction. Next suppose $z=1$. Then $x^M=(f,y,-1)$ with $v_t-1=f+y\le2f$. In this case~\eqref{eq:shift} reads
$3v_t=10f-10+5g_S+2g_G$, and so $4f+5g_S+2g_G\le13$. This rules out $s_G\ge4$, which would need $g_G\ge4$ and $v_t\ge
f_G\ge4$. It also rules out $s_M=f+1\ge4$, which would leave $f=3$, $g_S=g_G=0$ and $3v_t=20$. Finally suppose
$s_M\ge4$ and $z=0$. Then $g_M\ge4$, and $\sum D_A\ge0$ forces $v_t=10$, $g_S=g_G=0$ and $x^M=(4,4,0)$. But then
$\mu'_{a_1}=0$ on every arm, and~\eqref{eq:N} fails.

\emph{The case $\ka=5$.} Here $K=G$, $q=1$ and $e=4$. Suppose first that $s_M\ge4$. Then $f_M\ge4$, so $v_t\ge4$ and
$g_M\ge4$. If $z=0$, then $\sum D_A\ge0$ gives $v_t\ge4+4g_G$. So $g_S=0$, and $g_M=4$ because $3f_M=v_t+g_M\ge12$. This
leaves two possibilities. Either $v_t=14$ and $x^M=(6,6,2)$, and then $D_M=8$ is larger than $\sum D_A=2$. Or $v_t=8$,
$x^M=(4,4,0)$, $x^S=(4,4)$ and $x^G=(1,1,1,1,0)$, and then~\eqref{eq:N} fails. If $z\ge1$, then $1\le f_G+1\le g_G$, and
$v_t\le14-6g_G$. This gives $f_G=0$, so the entries of $x^G$, which add up to $v_t-4\ge0$, would add up to a negative
number.

Now suppose that $s_G\ge4$. If $z=0$, then $v_t\ge4+4g_G\ge20$, and this gives $g_S=0$, $g_M\le1$ and $g_G\le5$. Then
$\mu'_{a_1}=0$ on $S$ and on $M$, and~\eqref{eq:N} would need $g_G\ge7$. If $z\ge1$, then $s_G=f+1\ge4$, where
$f=f_G$. Here~\eqref{eq:shift} gives $5v_t=30f-30+15g_S+10g_M$. The nonnegative entries of $x^G$ give
$(1+z)f+3g_S+2g_M+z\le10$. So $z=1$, $f\in\{3,4\}$ and $g_M\le1$. If $g_S=1$, then $v_t=15$ and $\sum D_A\ge
D_S-(f+1)=3$, while~\eqref{eq:shift} gives $\sum D_A=-1$. Otherwise~\eqref{eq:N} needs $\mu'_{a_1}>0$ on $G$, so
$v_t-3\le4f-3$. This leaves only $f=3$ and $v_t=12$. There $\sum D_A=-4=D_G$, which forces $x^G=(3,0,0,0,-1)$. But the
entries of this vector add up to $2$, not $8$.

\emph{The case $\ka=6$.} Here $K=G$, $q=2$ and $e=3$, and $\mu'_{a_1}=x^G_1-x^G_2$ on $G$. Suppose first that
$s_M\ge4$. Then $4\le v_t\le8$, which forces $g_M=4$, $g_S=g_G=0$ and $v_t=8$. So $x^M=(4,4,0)$, $x^S=(4,4)$ and
$x^G=(1,1,1,1,1)$, and~\eqref{eq:N} fails. Next suppose $s_G\ge4$ and $z=0$. Then $\sum
D_A=(2v_t-6-3g_G)/5\ge0$, and~\eqref{eq:shift} gives $g_S\le1$, $g_M\le1$ and $g_G\le6$. Since $g_G<7$, the
condition~\eqref{eq:N} needs $g_S=1$. Then $g_M=0$, $g_G=4$ and $v_t=9$, so $f_G=2$, which is smaller than $s_G$.
Finally suppose $s_G\ge4$ and $z\ge1$. Then $s_G=f+1\ge4$ and $5v_t=30f-30+15g_S+10g_M$. The nonnegative entries of
$x^G$ give $(1+z)f+3g_S+2g_M+z\le9$. So $z=1$, $g_S=0$ and $g_M\le1$. Now~\eqref{eq:N} needs $\mu'_{a_1}>0$ on $G$,
which gives $v_t\le4f-1$. This contradicts $v_t\ge6f-6$.

So $s_A\le3$ for every arm, and~\eqref{eq:cs} gives $c_p\le3$.
\end{proof}

\begin{theorem}\label{thm:cyclic}
Let $\Gamma$ be the $n$-cycle with $n\ge3$, let $\la=\om_\ka$ and let $T=\C^\times_\hb$. Put $m=n$ if $n$ is odd and
$m=n/2$ if $n$ is even. If $s_{i_p}\cdots s_{i_\ell}\la$ has simple spectrum, then $c_p\le m$. For every $\ka$ the value
$m$ occurs.
\end{theorem}

\begin{proof}
Here $\Pi\cong\C[x,y]\rtimes\Z/n$ \cite{CBH}. So $I_\ka$ has a basis of boxes $(a,b)\in\Z_{\ge0}^2$. The box $(a,b)$ has
color $\ka+a-b$ and degree $a+b$, and the arrows send it to nonzero multiples of $(a-1,b)$ and $(a,b-1)$. Each point is
stable under the torus that scales $x$ and $y$, so it is spanned by the boxes of a Young diagram. A step of color $j$
adds all addable boxes whose content is $j$ modulo $n$. Two boxes have the same color and degree exactly when they lie
on one antidiagonal and their row indices differ by a multiple of $m$.

Take $\ka=0$. The $c$ boxes added by one step lie in different rows and different columns. Order them along the rim
of the diagram. Then the diagram contains the $c$ boxes $(a_c+c-k,b_1+k-1)$ for $1\le k\le c$. These lie on one
antidiagonal and have consecutive row indices. So $c\le m$.

For the value $m$, consider the staircases $(n-1)(m-1-b)$ and $1+(n-1)(m-1-b)$, $0\le b<m$. Both are $n$-cores
\cite[\S2.7]{JK}. Every $n$-core is reached from the empty diagram by steps that each add all addable boxes of one
residue, along a reduced word \cite{LM}. The second staircase comes from the first by adding its $m$ addable boxes,
which all have residue $-(m-1)$. It has $m$ rows, so no antidiagonal contains two of its boxes $m$ rows apart.
\end{proof}

\subsection*{Acknowledgments}
I thank Vasily Krylov for posing this question and for discussing the details with me. The question was posed
jointly by Dinkins, Karpov and Krylov \cite[\S5.4.2]{DKK}.

\subsection*{Statement on the use of AI}
The proofs in this paper were developed with Claude (Anthropic), a large language model; the key ideas came mainly
from the model. The text was drafted by the model and then revised by the author.

\end{document}